%% file: stochastic_corrector_window.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,longtable,array}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathmorphing}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\hypersetup{pdftitle={The stochastic corrector collapses at large copy number below the Eigen threshold q sigma = 1},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{law}{Approximation}
\theoremstyle{remark}
\newtheorem*{scope}{Scope}
\newtheorem*{idea}{Idea of the proof}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Mmin}{M_{\min}}
\newcommand{\Mmax}{M_{\max}}
\newcommand{\qt}{\tilde q}
\newcommand{\PalomarID}{\hfill\break\mbox{\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-09-000045&version=1}{PALOMAR-2026-12-09-000045, version~1}}}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00B894}
\definecolor{cyellow}{HTML}{F2A600}

\title{\bfseries The stochastic corrector collapses at large copy number\\ below the Eigen threshold $\boldsymbol{q\sigma=1}$}
\author{}
\date{7 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Why can additional copies reduce the growth of a stochastic corrector? We study dividing
compartments with $g$ unlinked genes, division size $N=2gM$ and independent assortment.
Each gene copy is faithful with probability $q$. Errors produce parasites whose relative copying
time is $\sigma$. At small $M$, a daughter may miss a gene. At large $M$, parasites can slow
division before selection between compartments restores the gene fraction.

We bound the spectral radius of the discounted renewal matrix $T(r)$. If $4^M\le g$, then
$\rho(T(r))<1$ for every $r\ge0$, independently of the nonnegative copying rates.
For fixed $0<q<1$, $\sigma>0$ and $q\sigma<1$, every $\varepsilon>0$ admits a single size
cutoff above which $\rho(T(r))<1$ whenever $gr\ge\varepsilon$. The cutoff is uniform over
gene counts, kinetic exponents in $[0,1]$ and admissible cooperation laws. Any nonnegative
renewal root therefore satisfies $gr^*=O_{q,\sigma}(\ln N/N)$. This bound does not imply
extinction at zero washout.

For $q\sigma>1$, a positive gene fraction in the balanced fluid equation converges to
$f^*=(q\sigma-1)/(\sigma-1)$. Finite computations support the predicted plateau $gr^*\to qf^*$,
but the passage from the fluid equation to the renewal root remains open. Lean 4 checks
the renewal bounds, the fluid convergence results and related hypercycle and linkage statements.
Separate finite-state calculations and simulations compare saturated copying, cyclic catalysis
and linkage. In the two-gene comparisons, a chromosome copied once per division outgrew
every segmented cell tested.
\end{abstract}

\section{Introduction}\label{sec:intro}
A single replicating template faces Eigen's error threshold: its length is limited by the inverse of
the per-nucleotide error rate \cite{eigen1971}. Storing more information requires $g\ge2$
cooperating genes. In bulk solution the hypercycle, in which each gene catalyzes the replication of
the next \cite{eigen77}, is destroyed by parasites that accept help without giving it
\cite{maynardsmith79}. The stochastic corrector model (SCM) \cite{szathmary87,grey95} instead places
unlinked genes in dividing compartments. Lineages that lose a gene by random assortment, or that are
choked by parasites, are outcompeted by better-balanced lineages. Zintzaras, Santos and Szathm\'ary
\cite{zintzaras02} found higher mutation tolerance for the SCM in their simulations.
Silvestre and Fontanari \cite{silvestre07} found that package models with linear replication
collapse against parasites, and Maynard Smith and Szathm\'ary argued that linkage into chromosomes is
selected once genes cooperate \cite{maynardsmith93a,maynardsmith93b}. How does the range of
viable copy numbers depend on assortment, relative parasite speed and the way genes cooperate?

Paper~I~\cite{paperI} studied the step before this one: how a dividing compartment without templates
can pass on information in the relative counts of its molecules, and when digital templates take
over. Here the templates are given, and the question is how many copies of each gene a compartment
can afford.

We call the set of nominal copy numbers $M$ that allow a lineage to outgrow a given washout
its copy-number window. We use $\Mmin$ and $\Mmax$ for the observed edges when they exist.
The notation does not assume a connected set or monotonicity in $M$.
Table~\ref{tab:summary} distinguishes proofs from calculations and simulations.
\begin{enumerate}
\item \textbf{A universal floor.} A daughter receives all $g$ genes with probability at most
$(1-2^{-2M})^g$. If $4^M\le g$, the renewal matrix is subcritical even at zero discount
(Theorem~\ref{thm:floor}).
\item \textbf{Share drift.} At $q=1$ the estimated threshold is about $0.7g$ for first-order
kinetics and $\frac12\log_2g+1.2$ for saturated copying (Proposition~\ref{prop:dich}).
\item \textbf{Quantitative collapse below the protocell Eigen threshold.} For $0<q<1$ and $q\sigma<1$, any
nonnegative renewal root obeys $r^*/r_0=O(\ln(gM)/(gM))$ uniformly in $g$, $M$, the
kinetic exponent and the admissible law (Theorem~\ref{thm:collapse}, Remark~\ref{rem:zero}).
\item \textbf{A plateau above it.} For $q\sigma>1$ the fluid model predicts
$f^*=(q\sigma-1)/(\sigma-1)$ and $r^*/r_0\to qf^*$ (Proposition~\ref{prop:fluid}). The line
$q\sigma=1$ is an Eigen threshold for protocells.
\item \textbf{A finite window check.} At one washout we bound the spectral radius on both
sides of one for all integer $1\le M\le19$ (Theorem~\ref{thm:cw}).
\item \textbf{Linkage and when segmentation wins.} A linked chromosome that is replicated once per
division has relative rate $q^g$ under the supplied renewal equation (Proposition~\ref{prop:link}).
It won every two-gene comparison we ran. Segmentation won some comparisons without that
checkpoint, at high fidelity with many genes, or with sufficiently slow parasites.
For $g\ge3$ we give the exact crossover between the two predicted rates
(Proposition~\ref{prop:cross}, Corollary~\ref{cor:slow}).
\item \textbf{Bulk parasites and a stability threshold.} With $q<1$, a parasite copied at least
as fast as its member precludes permanence in the positive bulk model (Theorem~\ref{thm:bulk}).
The elementary hypercycle has a nondecreasing log-product for $g\le4$ and a linearly unstable
centre for $g\ge5$ (Theorem~\ref{thm:dim}). Member loss in finite cells is a numerical
observation (Proposition~\ref{prop:cellhpc}).
\end{enumerate}

\begin{table}[!tbp]\centering\small
\caption{Summary of results. Lean denotes a machine-checked statement. Exact denotes enumeration
of the finite kernel with numerical solution, and MC denotes Monte Carlo estimates.
CW denotes Collatz--Wielandt bounds.}\label{tab:summary}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}@{}}\toprule
Result & Positive statement & Limitation & Status\\\midrule
Floor (Thm.~\ref{thm:floor}) & $\Pr(\text{viable})\le(1-2^{-2M})^g$ & $4^M\le g$ suffices for subcriticality & Lean\\
Share drift (Prop.~\ref{prop:dich}) & $M_0\approx0.7g$ ($\theta=0$), $\approx\frac12\log_2g+1.2$ ($\theta=1$) & Gaussian closure off by $\times2$ at large $g$ & exact + MC\\
Collapse (Thm.~\ref{thm:collapse}) & $q\sigma<1$: $gr^*=O_{q,\sigma}(\ln N/N)$ uniformly & $0<q<1$, root if present & Lean\\
Plateau (Prop.~\ref{prop:fluid}) & $q\sigma>1$: fluid fraction tends to $f^*$ & rate $qf^*$ predicted & Lean ODE + exact\\
Ceiling laws (\S\ref{sec:laws}) & $\sigma<1$: $\rho\approx1-2\ln2(1-\sigma)(1-q)gM$; $\sigma=1$: $\rho\sim[2\ln2(1-q)^2gM]^{-1}$ & derivations; $\sigma=1$ law fails at $(1-q)\sqrt{gM}\approx1$ & exact to $M=400$\\
Finite window (Thm.~\ref{thm:cw}) & $g=2$, $q=0.98$, $\sigma=0.7$, $\theta=0$, $\gamma=0.6r_0$: above threshold at $M=4,\ldots,18$ & integer $1\le M\le19$ only & CW bounds\\
Capacity (Prop.~\ref{prop:gmax}) & $\sigma=0.7$: $g_{\max}\approx28$ ($\theta=1$) vs $\approx7$ ($\theta=0$) at $q=0.99$ & brackets near the edge & MC\\
Linkage (Prop.~\ref{prop:link}) & $\rho_{\rm link}(M=1)=q^g$ exactly; wins at $g=2$ for every $q,\sigma$ tested & needs one copy per division & exact\\
Crossover, point mutants (Prop.~\ref{prop:cross}) & $\sigma=1$, $\theta=1$, $g=32$: SCM $0.77>q^g=0.725$ ($q=0.99$), $0.61>0.524$ ($q=0.98$) & needs high $q$; two seeds & MC\\
Crossover, slow parasites (Cor.~\ref{cor:slow}) & $0<q<1$, $q\sigma>1$: plateau beats $q^g$ iff $\sigma>\sigma^*$ for $g\ge3$ & rests on the fluid limit & exact check ($g=3$)\\
Bulk hypercycle (Thm.~\ref{thm:bulk}) & no eventual member floor for $0<\sigma\le1$, $q<1$ & $c>0$, $0<u_i\le1$ & Lean\\
Dimension threshold (Thm.~\ref{thm:dim}) & $g\le4$: shares stay above $\prod_jx_j(0)$; $g\ge5$: centre linearly unstable & classical; now formal; ODE only & Lean\\
Cell hypercycle (Prop.~\ref{prop:cellhpc}) & beats linear SCM in examples at $g=2,3,4$ & losses observed at $g=6,8$ & exact + MC\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Why more copies can hurt.} Increasing $M$ reduces the chance of losing a gene in
a balanced division. It also increases the number of opportunities for errors within the cell.
The two effects act at different stages of the same renewal cycle. Bounding its discounted
output lets us study the second effect even when no growth root has been shown to exist.

\paragraph{Organization.} Section~\ref{sec:model} sets up the model and the renewal operator.
Sections~\ref{sec:floor} and~\ref{sec:ceiling} treat the lower and upper edges, Section~\ref{sec:cw}
checks a finite range of copy numbers, Section~\ref{sec:link} compares segmentation with linkage, Section~\ref{sec:hpc}
treats the hypercycle and Section~\ref{sec:lab} translates the results into laboratory units.
Proofs are in the appendices.

\section{Model and renewal operator}\label{sec:model}
\paragraph{Cell.} A newborn protocell has composition $x=(n_1,\dots,n_g,u)$: $n_i$ copies of gene
$i$ and $u$ parasites, with $G=\sum_in_i$ and $n=G+u$. Molecules are added one at a time. Gene $i$ is
copied at rate $\Phi\,n_i^{1-\theta}\bar n^{\theta}$ with $\bar n=G/g$; the copy is faithful with
probability $q$ and otherwise is a parasite. Parasites are copied at rate $\Phi u/\sigma$, so $\sigma$
is the time a parasite takes to be copied relative to a gene: $\sigma<1$ describes faster (for example,
shorter) parasites and $\sigma>1$ slower ones. The collective activity is $\Phi=(\prod_in_i)^{1/g}/n$,
the geometric-mean catalysis per molecule. Every gene's product is needed for copying, so a cell
that has lost a gene stops ($\Phi=0$), and parasites contribute no catalysis but dilute it through
$n$. We also consider harmonic, minimum and arithmetic cooperation. At $N=2gM$ the cell
divides, independently assigning each molecule to either daughter with equal probability.
Thus $M=N/(2g)$ is a nominal newborn count per gene, even when actual counts differ.
The formal size bounds use positive integers $g,M$. Numerical examples can also specify $N$
directly. A viable daughter of size $N$ divides immediately. A sterile daughter or a path
stalled below $N$ produces no viable offspring.

The exponent $\theta\in[0,1]$ interpolates between first-order template kinetics ($\theta=0$,
copying proportional to template number) and zero-order, saturated kinetics ($\theta=1$, each gene
copied at the same rate in a viable cell). The saturation must be gene-specific. A single shared
polymerase that saturates in total template slows every gene by the same factor and leaves
$\theta=0$; $\theta>0$ needs a limitation that acts on each gene's own templates, such as product
inhibition by template duplexes, which gives parabolic growth and $\theta=\frac12$
\cite{vonkiedrowski86,szathmary89}, or a primer or binding site specific to each gene. The
normalization $\bar n^\theta$ matches the rates at equal shares. Away from balance, changing
$\theta$ can affect both share restoration and the total copying rate.

\paragraph{Competition.} Lineages compete by how fast they multiply. In a population growing at rate
$r$, a daughter produced after a cell cycle of length $\tau$ is worth $e^{-r\tau}$ of one produced at
once, because the population has grown by $e^{r\tau}$ in the meantime. Let $A(r)$ map a newborn to
its composition at division, discounted by $e^{-r\tau}$, and let $S$ give the binomial law of one daughter.
For viable newborns $x,z$ and division states $y$, the row convention gives
\begin{equation}\label{eq:EL}
 T(r)_{xz}=2\sum_y A(r)_{xy}S_{yz},\qquad \rho\bigl(T(r^*)\bigr)=1 .
\end{equation}
The factor two counts both daughters by symmetry and linearity of expectation. Their
compositions are dependent. We write $\rho(T)$ for spectral radius and $\rho=gr^*$ for
the relative rate when a nonnegative Euler--Lotka root exists. The reference $r_0=1/g$ is
the specific growth rate of a balanced, parasite-free fluid cell under the geometric, harmonic
and minimum laws. Its doubling time is $g\ln2$. We write $\rho_c=g\gamma$ for washout.

With independent exponential washout at rate $\gamma$, $T(\gamma)$ is the viable mean
offspring matrix. Under the usual finite-type branching assumptions \cite{jagers75}, a
reachable supercritical class permits survival with positive probability, while spectral
radius below one gives almost sure extinction. Indeed, in the latter case the expected
viable population in generation $k$ tends to zero with $T(\gamma)^k$. Interpreting a root
as a lineage growth rate requires the corresponding renewal assumptions.

\paragraph{Computation.} For small $(g,M)$ we enumerate the finite kernel by backward recursion
and solve \eqref{eq:EL} by numerical bisection. We call this the exact kernel because it avoids
sampling error. A reactor with $K=2000$ cells agrees within $0.8\%$ in four checks
(kernel/simulation: 0.30007/0.2985, 0.28465/0.2843, 0.15386/0.1527, 0.11820/0.1177). For large $(g,M)$
we use a stationary reactor simulation: $K\ge3200$ cells, at least 80 doubling times of burn-in from
an equilibrated population, and two independent seeds reported separately. Short scans from
parasite-free initial populations are biased upward near the window edge, and small reactors melt
down there; both biases were measured and are excluded (\S\ref{sec:gmax}).

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=0.92,every node/.style={font=\small}]
 \def\cell#1#2#3{\draw[thick,black!60,fill=black!3] (#1,#2) circle (#3);}
 \cell{0}{0}{1.0}
 \foreach \p/\c in {(-0.45,0.35)/cblue,(0.1,0.55)/cblue,(0.5,0.1)/corange,(-0.2,-0.3)/corange,(0.35,-0.5)/caqua,(-0.6,-0.15)/caqua}
   \fill[\c] \p circle (0.11);
  \node[align=center] at (0,-1.45) {balanced newborn\\ $g=3$, $M=2$};
 \draw[-{Latex[length=2.5mm]},thick] (1.25,0) -- node[above,align=center] {copy gene $i$:\\ $\Phi n_i^{1-\theta}\bar n^{\theta}$} (3.35,0);
 \cell{4.9}{0}{1.4}
 \foreach \p/\c in {(4.3,0.7)/cblue,(4.75,0.95)/cblue,(5.2,0.75)/cblue,(5.6,0.35)/corange,(5.4,-0.2)/corange,(4.9,0.25)/corange,(4.4,-0.5)/caqua,(4.95,-0.75)/caqua,(5.5,-0.75)/caqua,(4.1,0.1)/caqua}
   \fill[\c] \p circle (0.11);
  \foreach \p in {(5.85,-0.3),(4.75,-0.3)}
   \fill[black!45] \p circle (0.09);
 \node[align=center] at (4.9,-1.85) {mutants (prob.\ $1-q$) become\\ parasites, copied at $\Phi u/\sigma$};
 \draw[-{Latex[length=2.5mm]},thick] (6.45,0.45) -- (8.1,0.95);
 \draw[-{Latex[length=2.5mm]},thick] (6.45,-0.45) -- (8.1,-0.95);
 \node[align=center] at (7.2,1.55) {\footnotesize divide at\\[-1pt]\footnotesize $N=2gM$};
 \cell{8.95}{1.0}{0.78}
  \foreach \p/\c in {(8.65,1.25)/cblue,(9.05,1.4)/corange,(9.4,1.18)/caqua,(8.75,0.65)/cblue,(8.95,1.05)/caqua,(8.5,0.9)/caqua,(9.1,0.8)/caqua}
   \fill[\c] \p circle (0.11);
 \fill[black!45] (9.2,0.6) circle (0.09);
 \node[right] at (9.8,1.0) {viable};
 \cell{8.95}{-1.0}{0.78}
  \foreach \p/\c in {(8.7,-0.8)/cblue,(9.15,-0.7)/corange,(8.75,-1.25)/corange}
    \fill[\c] \p circle (0.11);
  \fill[black!45] (9.15,-1.2) circle (0.09);
  \node[right,align=left] at (9.8,-1.0) {sterile\\ (one gene lost)};
\end{tikzpicture}

\vspace{4pt}
\includegraphics[width=\textwidth]{figures/fig1_bells.pdf}
\caption{\textbf{(a)} One possible cycle. Six gene copies grow to ten gene copies and two
parasites (gray). The daughters receive eight and four molecules. Only the first has all three genes.
\textbf{(b)} The two-sided window at $g=2$, $q=0.98$ (exact kernel). at $M=1$ the computed lineage is subcritical; first-order
kinetics ($\theta=0$) need a larger $M$ than zero-order kinetics; faster parasites ($\sigma=0.7$)
cut the window off linearly. \textbf{(c)} The protocell Eigen threshold ($g=1$, exact kernel). For
$q\sigma>1$ the growth rate approaches the plateau $q(q\sigma-1)/(\sigma-1)$ (dashed); for
$q\sigma=0.96<1$ it falls to zero, as Theorem~\ref{thm:collapse} predicts for roots as $M\to\infty$.}\label{fig:model}
\end{figure}

\section{The lower edge}\label{sec:floor}
\begin{theorem}[Universal assortment floor]\label{thm:floor}
For any division composition with $\sum_i n_i\le2gM$, one daughter receives all $g$ genes
with probability $\prod_i(1-2^{-n_i})\le(1-2^{-2M})^g$. Thus for any nonnegative rates and
$r\ge0$, each row sum of $T(r)$ is at most $2(1-2^{-2M})^g$. If $4^M\le g$ then
$\rho(T(r))<1$, including at $r=0$.
\end{theorem}
\begin{idea}
If a count vanishes the product is zero. Otherwise independence gives the product, and
Jensen's inequality for the increasing concave function $x\mapsto\ln(1-2^{-x})$ gives the
bound. The discounted probability of reaching division is at most one. For $4^M\le g$,
$(1-2^{-2M})^g\le(1-1/g)^g<1/e<1/2$, so the maximum row sum is below one.
\end{idea}
\begin{scope}
Lean: \texttt{viable\_prob\_le}, \texttt{renewal\_rowsum\_le}, \texttt{floor\_specRad\_lt\_one}. The
bound uses nothing about the kinetics, so it applies to any division process with independent
fair coins. It is sharp in order: at $g=16$ it excludes $M\le2$, and the measured threshold at $q=1$,
$\theta=1$ is $M_0=3.0$.
\end{scope}

\paragraph{Share drift.} Above the floor, what costs fitness is unequal shares. With $\theta=0$ the
shares perform neutral drift, with relative variance of order $1/M$ per generation, and the only
restoring force is selection between cells, which is limited to about one bit per division. With
$\theta>0$ the kinetics restore shares themselves: a gene below its fair share is copied faster in
relative terms, and the linearized fluid share deviation contracts by $2^{-\theta}$ per generation.

\begin{proposition}[Share-drift dichotomy]\label{prop:dich}
At $q=1$ the estimated zero-washout survival thresholds $M_0(g)$ are
\begin{itemize}
\item $\theta=0$: $M_0\approx1.5,1.8,2.5,5,11.5,22$ for $g=2,3,4,8,16,32$, i.e.\ $M_0\approx0.7g$;
\item $\theta=1$: $M_0\approx2.6,3.0,3.7$ for $g=8,16,32$, i.e.\ $M_0\approx\frac12\log_2g+1.2$.
\end{itemize}
\end{proposition}
\begin{scope}
Exact kernel for $g\le3$, stationary Monte Carlo beyond. A Gaussian closure for the share variance
gives the share load
$\ell_{\rm share}=\frac{g-1}{2\ln2}\ln(1+2v/M)$, $v=\frac{\ln2}{2g}+\frac{v a^2}{1+2v/M}$,
$a=2^{-\theta}$, which adds to the assortment load $\ell_{\rm assort}=-\log_2(1-g2^{-2M})$ to within
$1$--$5\%$ at $g=2$. It has the right scaling but is optimistic by a factor of about two at large
$g$, because gene-count tails are not Gaussian.
\end{scope}

These data suggest that saturating replication shrinks the lower edge from linear to
logarithmic in $g$. Since the mutational exposure of a cell is proportional to $gM$, this is what
lets zero-order kinetics carry several times more genes (\S\ref{sec:gmax}).

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{figures/fig2_edges.pdf}
\caption{\textbf{(a)} Lower edge at $q=1$. The universal floor $M=\log_4g$ (Theorem~\ref{thm:floor},
gray) is a hard bound; first-order kinetics ($\theta=0$) need $M_0\approx0.7g$, zero-order kinetics
($\theta=1$) only $\frac12\log_2g+1.2$. \textbf{(b)} Upper edge at $g=1$, $q=0.98$: exact kernel
(dots) against the critical-tail law at $\sigma=1$ and the linear ceiling at $\sigma=0.7$ (lines).
In this example the linear ceiling is followed by a soft tail of parasite-choked lineages.}\label{fig:edges}
\end{figure}

\section{The upper edge}\label{sec:ceiling}
\subsection{Quantitative collapse below the protocell Eigen threshold}
\begin{theorem}[Quantitative large-$M$ collapse]\label{thm:collapse}
Let $g\ge1$, $\theta\in[0,1]$, $q\in(0,1)$ and $\sigma>0$ with $q\sigma<1$, and let the cooperation
law satisfy $\Phi\ge0$ and $\Phi n\le G/g$ (including geometric, harmonic and minimum). Put $\qt=\max(q,q\sigma)$, $\sigma_-=\min(\sigma,1)$ and
$\beta=\lceil2/(1-\qt)\rceil$. For positive integers $g,M$ with $N=2gM\ge726\,\beta^3\ln N$,
$\rho(T(r))<1$ whenever $gr\ge324\beta^3\ln N/(\sigma_-N)$. Hence any nonnegative root satisfies
\[
\frac{r^*(M)}{r_0}\ <\ \frac{324\,\beta^3\ln(2gM)}{\sigma_-\,2gM}\ \le\ \frac{4.4\cdot10^{3}\,\ln(2gM)}{\sigma_-(1-\qt)^3\,gM}.
\]
In fact, given $\varepsilon>0$, there is a cutoff $N_0(q,\sigma,\varepsilon)$ such that
$\rho(T(r))<1$ whenever $N\ge N_0$ and $gr\ge\varepsilon$. This holds uniformly in
$g,M,\theta$ and the cooperation law. Thus $gr^*\to0$ along any sequence of such roots
with $N\to\infty$.
\end{theorem}
\begin{idea}
Every path reaching division visits each total from its birth size to $N=2gM$.
At positive total rate, since $q\sigma<1$, the next molecule is a gene with probability at most $\qt G/n$, and the ratio of
the rising factorial $R_\beta(G)=G(G+1)\cdots(G+\beta-1)$ to $\Gamma(n+\qt\beta)/\Gamma(n)$ is an
exactly telescoping supermartingale over the cell cycle. Binomial halving divides $R_\beta$ by
about $2^\beta$ while the denominator falls only by $2^{\qt\beta}$; with $\beta\ge2/(1-\qt)$ the two
daughters together carry at most about half of the mother's weight. This handles gene-rich divisions.
Gene-poor cells may still divide, but slowly: all their rates are at most $\delta N/(g\sigma_-)$, and
the washout discount $e^{-r\tau}$ over at least $N/4$ reactions kills them. Balancing $\delta$
against the Lah-number correction of the halving step produces the rate $\ln N/N$. A
Collatz--Wielandt test vector turns these one-cycle estimates into a bound on the spectral radius.
\end{idea}
\begin{scope}\sloppy
Proof in Appendix~\ref{app:collapse}. Both inequalities are formalized in full on the renewal
operator of the model, for every admissible cooperation law (Lean \texttt{collapse\_specRad\_lt\_one},
\texttt{collapse\_rate\_le}). The uniform cutoff follows from $\ln N/N\to0$
(\texttt{collapse\_uniform}). Existence of a root and its interpretation as lineage growth
are outside the formalization. The critical-tail approximation below suggests a $1/M$ scale
at $\sigma=1$ but does not establish sharpness.
For slow parasites ($1<\sigma<1/q$) the bound holds with $\qt=q\sigma$: a slow parasite still wins if
mutation supplies it faster than its slowness costs.
\end{scope}

\begin{remark}[The zero-discount boundary]\label{rem:zero}
Step~3 uses $r>0$ to suppress slowly dividing cells. At $r=0$ the argument gives no such
suppression. Decay of a positive root does not prove extinction without washout or determine
the order of limits. Nor must a root exist. For the admissible law $\Phi\equiv0$ only viable
newborns already of size $N$ divide. The block returning to that size is $2^{1-N}I$, since
all molecules must go to one daughter. All other rows vanish, so $\rho(T(r))=2^{1-N}<1$
for $N\ge2$ and every $r\ge0$.
\end{remark}

\subsection{Above the threshold: the Eigen plateau}
\begin{proposition}[Protocell Eigen threshold]\label{prop:fluid}
For $0<q\le1$ and $q\sigma>1$, the fluid gene fraction starting in $(0,1]$ converges to
$f^*=(q\sigma-1)/(\sigma-1)\in(0,1]$. The fluid approximation predicts
\[
\lim_{M\to\infty}\frac{r^*(M)}{r_0}=q\,\frac{q\sigma-1}{\sigma-1}>0.
\]
For $0\le q<1$, $\sigma>0$ and $q\sigma<1$ the fluid fraction starting in $[0,1]$ tends to zero, consistent with Theorem~\ref{thm:collapse}.
\end{proposition}
\begin{idea}
In a balanced cell the gene fraction obeys $df/d\ln n=f(q/h(f)-1)$ with $h(f)=f+(1-f)/\sigma$. For
$\sigma>1$, $h$ increases and crosses $q$ at $f^*$, which attracts; at $f^*$ the cell grows at rate
$qf^*r_0$. For $q<1$ and $q\sigma<1$, $h>q$ on $[0,1]$ and positive $f$ decreases.
\end{idea}
\begin{scope}
Derivation in Appendix~\ref{app:fluid}. The fluid dynamics are in Lean: every trajectory of
\eqref{eq:fluid} started in $(0,1]$ converges to $f^*$ when $q\sigma>1$, and every trajectory started in
$[0,1]$ converges to $0$ when $q<1$ and $q\sigma<1$ (\texttt{fluidH\_plateau}, \texttt{fluid\_tendsto\_plateau},
\texttt{fluid\_tendsto\_zero}). The rate limit is a prediction for balanced geometric cooperation. Computed roots
agree with this prediction up to $M=256$ at $g=1$ and to $M=20$ at $g=2$ (Table~\ref{tab:fluid}; e.g.\
$(q,\sigma)=(0.9,2)$: $0.7225$ against $0.72$). In these computations the approach is from above and slow near the
threshold. The interchange of the fluid limit with the renewal root is not proved.
\end{scope}

For $0<q<1$, the line $q\sigma=1$ separates a proved renewal bound below the line
from a positive fluid prediction above it. The statements do not settle the critical line.
The restriction $q<1$ matters below it. At $q=1$ and $\sigma<1$, the fluid solution with
$f(0)=1$ stays at one.

\subsection{Ceiling laws}\label{sec:laws}
We approximate the upper edge by following one lineage and treating its parasites as a
branching process with immigration (derivations in Appendix~\ref{app:laws}).

\begin{law}[Linear ceiling, $\sigma<1$]
The growth deficit is the sum of the assortment and share loads of \S\ref{sec:floor} and a
mutational load, $\rho\simeq1-\ell_{\rm assort}-\ell_{\rm share}-\ell_{\rm mut}$, with $\ell_{\rm mut}=(1-q)gM\kappa(\sigma)$
and $\kappa(\sigma)\approx2\ln2\,(1-\sigma)$ (a numerical approximation). Exact checks at $g=1$,
$q=0.98$, $\sigma=0.7$: law $0.7338$, $0.468$, $<0$ against exact $0.7315$, $0.482$, $0.052$ at
$M=32,64,128$.
\end{law}

\begin{law}[Critical tail, $\sigma=1$]
The approximation gives $\ln2\cdot\rho=(1-\rho)^2/(2(1-q)^2gM)$, predicting $r^*\sim r_0/(2\ln2(1-q)^2gM)$. At $M=400$ ($g=1$,
$q=0.98$): exact $0.6229$, law $0.6271$.
\end{law}

Beyond the linear ceiling the exact kernel keeps a soft tail of parasite-choked lineages
(Figure~\ref{fig:edges}b), so the upper edge must be defined at a washout. Solving the linear law for
$\rho=\rho_c$, neglecting assortment and share loads for $\sigma<1$, gives
\begin{equation}\label{eq:Mmax}
\Mmax\approx\frac{1-\rho_c}{2\ln2\,(1-\sigma)(1-q)\,g}.
\end{equation}

\paragraph{A comparison with mutational load.} In one calculation at $\sigma=0.7$ and
$M=24$, the newborn parasite fraction was $0.410$ and the estimated mutational deficit was
$0.399$. Their proximity suggests an analogy with Haldane's load principle \cite{haldane37}.
The Price decomposition \cite{price70} gives a between-cell covariance
$\mathrm{Cov}(e^{-r^*\tau},f_{\rm birth})=-0.020$ for the newborn parasite fraction
$f_{\rm birth}$. These observations do not establish an identity between parasite fraction and growth deficit.

\section{Finite checks of the window}\label{sec:cw}
The entries of $T(r)$ are nonincreasing in $r\ge0$, hence so is its spectral radius.
If $\rho(T(\gamma))>1$, any nonnegative root lies above $\gamma$. If it is below one,
any such root lies below $\gamma$. For a nonnegative matrix $K$ and $v>0$,
\[
  \min_i (Kv)_i/v_i\le \rho(K)\le\max_i (Kv)_i/v_i
\]
by the Collatz--Wielandt inequalities \cite{seneta81}. Restriction to a principal submatrix
preserves a lower bound. Appendix~\ref{app:cw} gives the arithmetic and explains why
one can test the matrix indexed by division states.

\begin{theorem}[Finite spectral bounds]\label{thm:cw}
Take $g=2$ and $\theta=0$.
\textbf{(A)} For arithmetic cooperation, $q=4/5$, $\sigma=1/2$ and $\gamma=1/25$,
the rational tests give
\[
\begin{array}{c|ccc}
N&5&9&13\\ \hline
r&0&\gamma&\gamma\\
\rho(T(r))&\le0.94525&\ge1.02089&\le0.98820
\end{array}
\]
Here $M=N/4$ need not be an integer.
\textbf{(B)} For geometric cooperation, $q=0.98$, $\sigma=0.7$ and $\gamma=0.6r_0$,
the following bounds hold for the indicated integer sizes.
\begin{center}
\begin{tabular}{@{}rccrcc@{}}\toprule
$M$ & \multicolumn{2}{c}{$\rho(T(\gamma))$} & $M$ & \multicolumn{2}{c}{$\rho(T(\gamma))$}\\\midrule
1 & $\le$ & 0.72508 & 11 & $\ge$ & 1.05398\\
2 & $\le$ & 0.91789 & 12 & $\ge$ & 1.04819\\
3 & $\le$ & 0.99320 & 13 & $\ge$ & 1.04163\\
4 & $\ge$ & 1.02956 & 14 & $\ge$ & 1.03449\\
5 & $\ge$ & 1.04874 & 15 & $\ge$ & 1.02688\\
6 & $\ge$ & 1.05873 & 16 & $\ge$ & 1.01892\\
7 & $\ge$ & 1.06316 & 17 & $\ge$ & 1.01067\\
8 & $\ge$ & 1.06396 & 18 & $\ge$ & 1.00219\\
9 & $\ge$ & 1.06227 & 19 & $\le$ & 0.99355\\
10 & $\ge$ & 1.05878 & & & \\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{scope}
Lean checks the general upper bound (\texttt{specRad\_le\_of\_test}). The finite calculations
are separate computer-assisted arguments. Rational arithmetic in (A) and outward integer
bounds in (B) give the displayed inequalities. Among the integers $1$ through $19$,
precisely $4$ through $18$ are supercritical in (B). We neither interpolate in $M$ nor
exclude a second window at larger sizes by this calculation.
\end{scope}

\section{Capacity and linkage}\label{sec:link}
\subsection{Window collapse and gene capacity}\label{sec:gmax}
For integer sizes, supercriticality requires $M>\log_4g$. Below the threshold,
Theorem~\ref{thm:collapse} bounds $g$ at every fixed positive relative washout.
The linear ceiling approximation for $\sigma<1$ charges a cost proportional to $gM$. We denote the largest viable gene count at the chosen washout by $g_{\max}$. Heuristically, $g\Mmin\approx0.7g^2$ at $\theta=0$, giving
$g_{\max}^2\propto1/(1-q)$, and $g\Mmin\approx g(\frac12\log_2g+O(1))$ at $\theta=1$, giving
$g_{\max}\ln g_{\max}\propto1/(1-q)$. Capacity must be defined at a washout, because a soft tail
persists beyond the ceiling and the checkpointed rate is positive for $q>0$; we use $\rho_c=0.2$.

Near the edge two simulation biases are large. Starting from parasite-free cells overestimates
$\rho$ until the parasite load builds up over $\sim10^2$ generations ($g=2$, $M=24$: short run $0.561$,
exact $0.529$). Small reactors ($K=800$) melt down at true $\rho\approx0.1$--$0.3$ within
$10^2$--$10^3$ generations, while larger ones do not. Table~\ref{tab:gmax} uses stationary runs only.

\begin{table}[!htbp]\centering\small
\caption{Best stationary $\rho$ over $M$ at $\sigma=0.7$ (two seeds; 0 = extinct), and the capacity
$g_{\max}$ at $\rho_c=0.2$. The linked chromosome is exact.}\label{tab:gmax}
\begin{tabular}{@{}llll@{}}\toprule
architecture, $q$ & $g$: best $\rho$ (seeds) & & $g_{\max}(0.2)$\\\midrule
SCM $\theta=0$, $0.99$ & 6: 0.29, 0.31 & 8: 0.01, 0.17 & $[6,8)$\\
SCM $\theta=0$, $0.995$ & 10: 0.14, 0.21 & 12: 0.02, 0.13 & $\approx10$ (marginal)\\
SCM $\theta=1$, $0.99$ & 24: 0.29, 0.31 & 28: 0.12--0.27\,/\,0;\ 32: 0, 0 & $\approx28$\\
SCM $\theta=1$, $0.995$ & 40: 0.37, 0.38 & 48: 0.08--0.27\,/\,0 & $\approx46$\\
cell hypercycle, $0.99$ & 5: 0.41 & 6: extinct ($M\le64$) & 5\\
linked chromosome, $0.99$ / $0.995$ & \multicolumn{2}{l}{$\rho=q^g$} & 160 / 321\\\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Capacity]\label{prop:gmax}
At $\sigma=0.7$ and $\rho_c=0.2$, we estimate that zero-order kinetics carry about four times as many genes as
first-order kinetics ($\approx28$ against $\approx7$ at $q=0.99$; $\approx46$ against $\approx10$ at
$q=0.995$). Doubling $1/(1-q)$ multiplies $g_{\max}^{\theta=0}$ by $\approx1.4\approx\sqrt2$ and
$g_{\max}^{\theta=1}$ by $\approx1.65$, against $1.74$ predicted by $g\ln g\propto1/(1-q)$.
\end{proposition}
\begin{scope}
Stationary Monte Carlo; the values near $\rho_c$ are brackets. Interior values agree with the additive
budget $\rho\approx\rho_{q=1}(g,M)-(1-q)gM\kappa(\sigma)$ (e.g.\ $\theta=1$, $g=16$, $M=6$: $0.51$
measured, $0.49$ predicted).
\end{scope}

\subsection{The linked chromosome}
Put all $g$ genes on one chromosome, synthesized at the same speed per nucleotide as the segmented
genes. The linked cell is then the $g=1$ cell with fidelity $q^g$ under independent copying errors, without assortment or share load.
\begin{proposition}[Linkage identity]\label{prop:link}
A linked chromosome cell born with one copy that divides after one replication has
$\rho_{\rm link}=q^g$ exactly. With $M_{\rm link}\ge2$ copies per newborn (no single-copy checkpoint)
we observe decreasing rates in the example below.
\end{proposition}
\begin{idea}
At $M=1$ the newborn makes one copy at rate $R=r_0$. A faithful copy leaves two intact
chromosomes and an error leaves one. At each split the two molecules separate with probability
$1/2$. Otherwise a daughter already at division size splits immediately, so separation occurs
almost surely with no further copying. The expected number of intact singletons is $1+q^g$.
The exponential holding time then gives $(1+q^g)R/(R+r)=1$, hence $r=q^gR$.
\end{idea}
\begin{scope}
Lean checks the holding-time transform and the algebra of the supplied renewal equation.
The checkpoint argument is conventional. For $M_{\rm link}\ge2$ the exact $g=1$ kernel gives, at $g=2$, $q=0.85$, $\sigma=1$:
$0.723,0.605,0.529,0.473$ for $M_{\rm link}=1,\dots,4$, and $0.388$ at $M_{\rm link}=4$ when the
chromosome's parasites are $g$ times faster ($\sigma_{\rm link}=\sigma/g$, a deletion of all but one
gene). The single-copy checkpoint requires replication and division to be coupled exactly.
\end{scope}

\subsection{When does segmentation beat linkage?}
The Eigen intuition suggests that segmentation should win when copying is noisy, because each
segment is shorter than the chromosome. We tested this directly.

\begin{proposition}[Segmentation versus linkage]\label{prop:cross}
\textbf{(a) Small $g$: linkage wins.} At $g=2$, for $\sigma\in\{1,1.5\}$, $\theta\in\{0,1\}$ and
$q\in\{0.25,0.35,\dots,0.95\}$, and at $g=3$, $\sigma=1$, $\theta=1$, $q\in\{0.65,0.85,0.95\}$, the
best segmented cell over $M\le12$ grows more slowly than the checkpointed chromosome at every point
(exact; e.g.\ $g=2$, $\sigma=1$, $\theta=1$: $0.155$ vs $0.423$ at $q=0.65$; $0.514$ vs $0.723$ at
$q=0.85$; $0.782$ vs $0.903$ at $q=0.95$). Below $q\approx0.5$ the segmented cell is extinct while the
chromosome is not.\\
\textbf{(b) Against chromosomes without a checkpoint.} The segmented cell with $\theta=1$ beats a
chromosome carried at $M_{\rm link}=4$ copies at $g=2$, $\sigma=1$, $q=0.85$ (e.g.\ $0.514$ against $0.473$, or
$0.388$ with $\sigma_{\rm link}=\sigma/g$).\\
\textbf{(c) Many genes, high fidelity, point mutants: segmentation can win.} At $\sigma=1$, $\theta=1$
(stationary simulation, two seeds): at $g=32$ the segmented cell gives $0.770/0.769$ ($M=11$)
against $q^g=0.725$ at $q=0.99$, $0.616/0.605$ ($M=9$) against $0.524$ at $q=0.98$, and
$0.207/0.206$ ($M=8$) against $0.194$ at $q=0.95$; at $g=64$, $q=0.99$ it gives $0.674/0.669$
($M=8$) against $0.526$, so the margin widens with $g$. At $q=0.95$, $g=16$ the
chromosome still wins ($0.426$ vs $0.440$), and at $g=48$ the segmented cell is nearly extinct
($\le0.012$ vs $0.085$). We observed extinction in the tested cases with $q\le0.9$ and $g\ge16$.
\end{proposition}
\begin{scope}
Parts (a) and (b) use the finite kernel; part (c) is stationary Monte Carlo and its margins are small. The
mechanism is the critical-tail law: at $\sigma=1$ the segmented cell's mutational loss is about
$(1-q)\sqrt{2\ln2\,gM}$, against $g(1-q)$ for the chromosome, so this approximation favors segmentation only if
$M<g/(2\ln2)\approx0.72g$ and the remaining assortment and share loads are small, which needs large
$g$ and zero-order kinetics; and the law itself holds only while $(1-q)\sqrt{gM}$ is well below one,
which needs high fidelity. For $\sigma<1$ the linear ceiling charges $2\ln2(1-\sigma)(1-q)gM$, more
than the chromosome's $g(1-q)$ once $M>1/(2\ln2(1-\sigma))$, which is below the lower edge unless
$\sigma\gtrsim0.9$. The same law fixes the capacity scaling at $\sigma=1$: with $M\approx M_0\propto\ln g$
it predicts $g_{\max}\ln g_{\max}\propto(1-q)^{-2}$, against $g_{\max}\propto(1-q)^{-1}$ for the
chromosome, suggesting a crossover if the approximation remains valid as $q\to1$. The measured capacities at $\rho_c=0.2$
($g_{\max}<8$ at $q=0.85$, $8\le g_{\max}<16$ at $q=0.90$, $g_{\max}\approx32$ at $q=0.95$) agree with
the predicted ratios ($\approx7$ and $\approx12$ from the $q=0.95$ value).
\end{scope}

\paragraph{Why the chromosome wins at small $g$.} The checkpointed chromosome never carries a
parasite into the next generation. When its single copy is faulty, repeated immediate division eventually separates the intact
parent from the mutant, which ends up in a sterile daughter, so every newborn that grows starts
parasite-free and the lineage pays only the factor $q^g$. A segmented cell cannot do this. At $M=1$
it loses genes at division (Figure~\ref{fig:model}b), so it must carry several copies of each gene,
and then a fresh parasite usually shares a viable daughter with working genes and goes on consuming
copies for generations. At small $g$ this inherited load costs more than the chromosome's lower
fidelity $q^g$; only when $q^g$ becomes small, at many genes, can segmentation overtake (part (c)).

Above the Eigen threshold the comparison has a closed form, because the segmented plateau of
Proposition~\ref{prop:fluid} does not depend on $g$ while the chromosome's growth $q^g$ does.
\begin{corollary}[Slow parasites]\label{cor:slow}
Let $0<q<1$ and $q\sigma>1$. The segmented plateau $q(q\sigma-1)/(\sigma-1)$ exceeds $q^g$ if and only if
\[
\sigma>\sigma^*(g,q)=\frac{1-q^{g-1}}{q\,(1-q^{g-2})}\qquad(g\ge3);
\]
for $g=2$ it never does, since $(q\sigma-1)/(\sigma-1)<q$. As $g\to\infty$, $\sigma^*\downarrow1/q$:
thus for each fixed $\sigma>1/q$ the predicted plateau wins for sufficiently large $g$.
\end{corollary}
\begin{scope}
Lean checks the algebraic comparison and the limit of $\sigma^*$. Monotonicity follows
by writing $\sigma^*=1/q+(1-q)q^{g-3}/(1-q^{g-2})$. Applying the comparison to limiting
renewal roots requires the plateau prediction. Exact check at $g=3$, $q=0.9$, $\theta=1$, where $\sigma^*=2.11$: at
$\sigma=3$ the renewal root rises through $0.676$, $0.713$, $0.730$, $0.739$, $0.744$ for $M=4,\dots,8$
and overtakes $q^3=0.729$ at $M=6$ on its way to the plateau $0.765$; at $\sigma=1.5<\sigma^*$ it reaches only
$0.661$ ($M=6$; plateau $0.63$). A parasite slowed threefold is, for instance, one that the
functional polymerase copies poorly.
\end{scope}

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{figures/fig3_linkage.pdf}
\caption{Segmentation versus linkage. \textbf{(a)} Small $g$ (exact, $g=2$): the best segmented cell
(dots) never reaches the checkpointed chromosome $q^g$ (line), but zero-order segmentation beats a
chromosome carried at four copies (dashed). \textbf{(b)} Many genes ($\sigma=1$, $\theta=1$,
stationary simulation, best $M$ shown): the segmented cell overtakes $q^g$ around $g\approx32$ at high
fidelity, but dies at lower fidelity.}\label{fig:link}
\end{figure}

\section{Stochastic corrector versus hypercycle}\label{sec:hpc}
\begin{theorem}[Bulk hypercycle]\label{thm:bulk}
Take $c>0$, $0\le q<1$ and $0<\sigma\le1$. Consider any positive solution of the well-mixed
bulk equations on $t\ge0$ with common dilution and $0<u_i(t)\le1$ for every parasite.
Then $\frac{d}{dt}\ln(u_i/x_i)\ge c(1-q)x_{i-1}$. For every $\delta>0$ and every $T\ge0$
some member falls below $\delta$ at some $t\ge T$.
\end{theorem}
\begin{idea}
The parasite receives the same catalysis as its member and also the member's mutant flux, so the
log-ratio grows at least at rate $c(1-q)x_{i-1}$. If all members stayed above $\delta>0$, the log-ratio
would grow at least linearly and, since $u_i\le1$, force $x_i\to0$.
\end{idea}
\begin{scope}
Lean: \texttt{bulk\_log\_ratio\_deriv\_ge}, \texttt{bulk\_not\_permanent}.
Numerically (LSODA to $t=2\cdot10^4$) every member falls below $5\cdot10^{-4}$ for $g=2,3,4$,
$q\in\{0.999,0.99,0.9\}$, $\sigma\in\{1,0.8\}$.
\end{scope}

\begin{theorem}[Dimension threshold]\label{thm:dim}
For a positive solution on the real line of the elementary hypercycle $\dot x_i=x_i(x_{i-1}-\phi)$ on the simplex, with
$\phi=\sum_jx_jx_{j-1}$ and $V=\sum_i\ln x_i$:
\begin{enumerate}
\item for $g\le4$, $\dot V=1-g\phi\ge0$, with explicit sums of squares; hence every member share
is at least $\prod_jx_j(0)>0$ for all $t\ge0$;
\item for $g\ge5$ there are interior points with $\dot V<0$, and the interior equilibrium is linearly
unstable along a direction tangent to the simplex, since $\cos(2\pi/g)>0$.
\end{enumerate}
\end{theorem}
\begin{idea}
On the simplex, $1-2\phi=(x_1-x_2)^2$, $1-3\phi=\frac12\sum(x_i-x_j)^2$ and
$1-4\phi=(x_1-x_2+x_3-x_4)^2$. For $g\ge5$, as two adjacent shares approach $\frac12$, $\phi$ approaches $\frac14>\frac1g$. Thus nearby interior points have $\phi>1/g$. The Jacobian at $x_i=1/g$ is a circulant; on directions tangent to the
simplex its eigenvalues are $e^{-2\pi ik/g}/g$, $k=1,\dots,g-1$.
\end{idea}
\begin{scope}\sloppy
Appendix~\ref{app:hc} proves the drift and Jacobian formulas. Appendix~\ref{app:lean} lists
the six checked declarations. The stability threshold is classical
\cite{eigen77,hofbauer91,hofbauer98}. The bound in (1) depends on the initial point and assumes
a positive simplex solution defined on the real line. Uniform permanence in every dimension
is a separate classical result \cite{hofbauer98}. In (2) the Jacobian has an unstable mode
in the complexified tangent space. Modes with $k$ near $g/2$ have negative real part, so the
centre is a saddle. Loss of members in finite cells is a numerical observation
(Proposition~\ref{prop:cellhpc}).
\end{scope}

\begin{proposition}[Cell hypercycle]\label{prop:cellhpc}
On matched footing (member $i$ copied at rate $(n_{i-1}/n)n_i$; the parasite receives the mean
member catalysis), the cell hypercycle beats the linear ($\theta=0$) stochastic corrector for
$g=2,3,4$ in the following examples. At $g=2$, $M=7$, $q=0.98$, $\sigma=1$, $\rho=0.860$ against $0.723$; at $g=3$, $M=4$,
$0.706$ against $0.460$; at $g=4$, $M=16$, $q=0.99$, $0.838$ against $0.658$. It loses to the
zero-order corrector ($0.887$, $0.816$, $0.983$). For larger $g$, small shares during oscillations can lead to member loss in a finite
cell. Computed minima along periodic solutions were $1.4\cdot10^{-3}$ at $g=5$ and
$6.2\cdot10^{-13}$ at $g=10$, with a rough fit $10^{7.4-2g}$. We observed extinction
at $g=6,8$ for the tested $M\le64$, even at $q=1$.
\end{proposition}
\begin{scope}
Exact kernel at small $g$, Monte Carlo at large $M$; deterministic limit-cycle minima from the
replicator ODE. At $g=2$ both genes have rate $n_1n_2/n$. Saturated copying also equalizes their rates, although the common rate can differ.
\end{scope}

These comparisons complement the simulations of Zintzaras, Santos and Szathm\'ary
\cite{zintzaras02}. The instability of the centre alone implies no finite-cell loss probability.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{figures/fig4_hc_lab.pdf}
\caption{\textbf{(a)} The hypercycle's dimension threshold: minimum share in the numerical ODE trajectories (dots) and the fit $10^{7.4-2g}$; for $g\le4$ Theorem~\ref{thm:dim} gives a positive lower bound depending on the initial shares. At $g\ge5$ linear instability coexists with deterministic permanence.
\textbf{(b)} Design chart for genes of $k=30$ nt at washout $\rho_c=0.2$: a checkpointed chromosome is
viable below the solid line $g\,k\,\varepsilon\approx\ln5$; segmented cells need the error rates marked
by diamonds ($\theta=1$) and squares ($\theta=0$) (stationary capacities at $\sigma=0.7$). The shaded band is the
error range of reported polymerase ribozymes.}\label{fig:hc}
\end{figure}

\section{Laboratory units}\label{sec:lab}
\paragraph{Dictionary.} A gene of $k$ nucleotides copied with per-nucleotide error $\varepsilon$ has
$q=(1-\varepsilon)^k$, so $1-q\approx k\varepsilon$. If replication time scales with length, a
parasite of length $\ell_p$ has $\sigma=\ell_p/k$: $\sigma=0.3$ is a $70\%$ deletion, and point
mutants have $\sigma=1$. A parasite with $\sigma>1$ is copied more slowly than a gene, for instance
because the gene's product preferentially copies functional templates. $M$ is the nominal copy number per gene at birth
and $N=2gM$ the total at division. For $\sigma<1$, the linear approximation suggests
\[
\Mmin(g,\theta)\lesssim M\lesssim\Mmax\approx\frac{1-\rho_c}{2\ln2\,(1-\sigma)(1-q)\,g},
\]
with $\Mmin\approx0.7g$ for first-order and $\frac12\log_2g+1.2$ for saturated copying.

\paragraph{Worked example: a split polymerase ribozyme.} Reported RNA polymerase ribozymes copy
with per-nucleotide errors of roughly 1--3\% \cite{johnston01,wochner11,tjhung20}. Consider a
polymerase split into $g=3$ fragments of $k=30$ nt, as in the assembly of a ribozyme from
fragments, at $\varepsilon\in\{0.25,0.5,1,2.5\}\%$. (A four-fragment version is beyond the state
space the exact solver handles at these copy numbers and is omitted.) Table~\ref{tab:worked} compares segmented
protocells with one concatenated strand.
\input{worked_table.tex}

\begin{table}[!htbp]\centering\small
\caption{Four measurements that decide protocell genome capacity.}\label{tab:four}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}\toprule
Quantity & How to measure & What it decides\\\midrule
Kinetic order $\theta$ & copying rate of one gene against its own template concentration, the other genes fixed; saturation in its own template means $\theta\to1$ (saturation of a shared polymerase does not count) & lower edge $0.7g$ ($\theta=0$) vs $\frac12\log_2g$ ($\theta=1$); capacity $\times4$\\
Fidelity $q$ and parasite speed $\sigma$ & $q=(1-\varepsilon)^k$ under independent errors; relative copying rate of deletion or point mutants & which side of $q\sigma=1$; slope of the ceiling $2\ln2(1-\sigma)(1-q)$\\
Copy-number control $M$ & distribution of template copies per vesicle at division (single-vesicle sequencing or fluorescence) & whether $M$ sits in $[\Mmin,\Mmax]$; a single-copy checkpoint for chromosomes\\
Washout $\rho_c$ & vesicle dilution or loss rate relative to the doubling rate of a healthy vesicle & where the window is cut; capacity $g_{\max}(\rho_c)$\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Reading the example.} At the accurate end of reported ribozyme fidelity ($\varepsilon=1\%$)
only the strand that is copied once per division survives a washout $\rho_c=0.2$ ($0.405$ against
$0.153$ for the segmented cell); at $2.5\%$ nothing does. The segmented cell with $\sigma=1$ is close to the strand with three copies and relative parasite time one at $\varepsilon\le0.5\%$ and beats it at those two fidelities when the strand's parasites are deletions, while
short deletion parasites ($\sigma=0.3$) eliminate the segmented cell above $\varepsilon=0.25\%$. The example compares four fidelities at one gene count. It cannot establish a general
fidelity threshold for the advantage of segmentation.

\paragraph{What to measure.} Table~\ref{tab:four} lists the four quantities that place a laboratory
protocell system in this phase diagram. Two carry most of the leverage. Gene-specific saturation
($\theta\to1$) turns the lower edge from linear to logarithmic in $g$ and multiplies the gene capacity
about fourfold at fixed fidelity. Coupling replication to division tightly enough to copy a
chromosome exactly once per cycle decides whether linkage or segmentation is the better architecture.

\section{Verification and availability}\label{sec:verification}
\begin{itemize}
\item \textbf{Lean 4 (machine-checked).} A Lean~4 package (v4.35.0) on Mathlib
\cite{lean4,mathlib2020} states the floor, the quantitative collapse theorem, the cooperation laws,
the fluid dynamics, the linkage identity, the slow-parasite corollary and both hypercycle theorems
over a literal encoding of the model. The proof library and solution compile with warnings as errors and without
\texttt{sorry}, and every statement depends only on \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Appendix~\ref{app:lean} maps declarations to results.
\item \textbf{Conventional arguments.} We use standard branching and renewal theory under its
usual hypotheses. The checkpoint derivation and finite Collatz--Wielandt calculations in
Theorem~\ref{thm:cw} lie outside Lean.
\item \textbf{Numerical evidence.} Kernel enumeration, numerical root finding and reactor
simulations support the comparisons. The fluid rate prediction and ceiling laws are approximations.
\end{itemize}
What is \emph{not} established: the limit $M\to\infty$ of Proposition~\ref{prop:fluid} as a theorem
(the fluid ODE itself is formal); the
ceiling laws as theorems; the crossover of Proposition~\ref{prop:cross}(c) beyond two seeds at each
point; a formal proof that a checkpointed chromosome dominates every segmented cell at small $g$;
and the model extensions listed in the Discussion.

\section{Discussion}\label{sec:discussion}
The two edges reflect different constraints. At small copy number even balanced division
can leave a daughter without a gene. At large copy number below $q\sigma=1$, any fixed
positive relative washout eventually exceeds every possible nonnegative renewal root,
uniformly across the admissible cooperation laws. At $q\sigma>1$ the balanced fluid
equation instead predicts a positive plateau. Establishing that prediction for renewal
roots would require controlling the effect of selection between unequal compartments.

The numerical results suggest that restoring unequal gene shares can widen the window.
At $\sigma=0.7$ and relative washout $0.2$, the estimated gene capacity under saturated
copying was about four times that under first-order copying. The linkage comparison also
depends on the division rule. A chromosome copied once per division won every two-gene
comparison tested. Segmentation sometimes won without that checkpoint, at high fidelity
with many genes, or with slow parasites. These comparisons leave open the evolutionary
order in which the two architectures arose.

Three extensions would test this picture: unequal or size-dependent division; recombination between
segments; and a mechanistic model of the replication--division checkpoint, whose cost decides the
crossover. On the formal side, the fluid limit of Proposition~\ref{prop:fluid} and a coupling proof
of linkage dominance at small $g$ are the natural next theorems.

\paragraph{Note on method.} The research was run as a sequence of explicit hypotheses, each with a
prediction and a test; several of the claims above are the survivors of refuted alternatives (a
drift-slowing closure at $\sigma=1$, a Gaussian share closure at large $g$, and a small-$g$
segmentation advantage).

\paragraph{Availability.} The \href{https://github.com/lixiviant-ai/palomar-stochastic-corrector-collapse/tree/afd87ea5edbb4a06f429567c15fb8ab856b369ba}{Lean package} accompanies this manuscript. Palomar record: \PalomarID.

\paragraph{Use of AI tools.} The text was AI-generated. The proofs, the Lean formalization, the
simulation code and the manuscript were developed with Claude Opus~5.5 (Anthropic), directed by the
author. Codex added the uniform corollary of Theorem~\ref{thm:collapse}, revised the exposition and checked the finite spectral bounds using rational and integer arithmetic. The author takes responsibility for the content. Lean checked the formal statements; the
conventional proofs and numerical results have not been independently checked or peer reviewed.

\appendix
\input{appendix_collapse.tex}
\input{appendix_other.tex}
\input{appendix_lean.tex}

\end{document}

%% file: worked_table.tex
\begin{table}[!htbp]\centering\small
\caption{Worked example: polymerase split into $g=3$ fragments of $k=30$ nt (finite kernel;
segmented values are the best over $M\le6$). The concatenated
strand is shown with a single-copy checkpoint ($M=1$, $\rho=q^g$) and without one ($M=3$, with
relative parasite times $1$ and $1/g$).}\label{tab:worked}
\begin{tabular}{@{}cccccccc@{}}\toprule
 & & & \multicolumn{2}{c}{segmented, $\theta=1$} & \multicolumn{3}{c}{concatenated strand}\\
\cmidrule(lr){4-5}\cmidrule(l){6-8}
$g$ & $\varepsilon$ & $q$ & $\sigma=1$ & $\sigma=0.3$ & $M=1$ & $M=3$, $1$ & $M=3$, $1/g$\\\midrule
3 & 0.25\% & 0.928 & 0.642 & 0.272 & 0.798 & 0.644 & 0.590\\
3 & 0.5\% & 0.860 & 0.428 & extinct & 0.637 & 0.413 & 0.352\\
3 & 1\% & 0.740 & 0.153 & extinct & 0.405 & 0.183 & 0.162\\
3 & 2.5\% & 0.468 & extinct & extinct & 0.102 & 0.031 & 0.032\\
\bottomrule\end{tabular}
\end{table}

%% file: appendix_collapse.tex
\section{Proof of Theorem~\ref{thm:collapse}}\label{app:collapse}
The proof uses \texttt{collapse\_specRad\_lt\_one}, \texttt{collapse\_rate\_le} and \texttt{collapse\_uniform}
(Appendix~\ref{app:lean}). The Lean proof follows the plan below on the finite renewal matrix. It
replaces the Gamma-function ratios $P_\alpha$ by the finite products
$Q_\alpha(n)=\prod_{1\le m<n}(1+\alpha/m)$, which telescope in the same way, and it chooses some
intermediate constants differently (the small-daughter cut and the oversized weight
$L=N^{2\beta+2}$); the hypotheses and constants of the theorem are the same.

Fix $g\ge1$, $\theta\in[0,1]$, $q\in(0,1)$ and $\sigma>0$ with $q\sigma<1$; put
$\tilde q=\max(q,q\sigma)<1$ and $\sigma_-=\min(\sigma,1)$. Write $N=2gM$ with $M\ge1$ an integer, so $N\ge2$. For a composition
$x=(n_1,\dots,n_g,u)$ let $G=\sum_in_i$ and $n=G+u$. Each reaction adds one molecule. Every path to division passes through
the totals $n_x,n_x+1,\dots,N$ in order. A zero total rate before division gives zero
mass to all subsequent steps. In the embedded chain below, use the displayed transition
probabilities where the total rate is positive and kill a stalled path. A daughter of a mother with $G_N$ genes and $N-G_N$ parasites receives
$G'\sim\mathrm{Bin}(G_N,\tfrac12)$ genes and an independent $U'\sim\mathrm{Bin}(N-G_N,\tfrac12)$
parasites, so its total is $n'\sim\mathrm{Bin}(N,\tfrac12)$. A composition with some $n_i=0$ is
\emph{sterile}: it never divides, its row of $T(r)$ vanishes, and deleting the sterile states does not
change the spectral radius (the kernel is block triangular with a zero diagonal block). All vectors
below are defined on viable states and extended by zero to sterile ones. Throughout, $\rho:=r/r_0=gr$.

\paragraph{Step 0: one-step supermartingale.} Gene $i$ is copied at rate $\Phi\,n_i^{1-\theta}\bar
n^{\theta}$, faithfully with probability $q$, and parasites replicate at rate $\Phi u/\sigma$. Let
$W=\sum_in_i^{1-\theta}\bar n^\theta$. Then $W\le G$ by concavity for $0\le\theta\le1$. For positive total rate,
\begin{equation}\label{eq:pgene}
\Pr(\text{next molecule is a gene}\mid x)=\frac{qW}{W+u/\sigma}\le\frac{\tilde q\,G}{G+u}=\frac{\tilde qG}{n}.
\end{equation}
The cooperation factor $\Phi$ cancels, so \eqref{eq:pgene} holds for every cooperation law. For
$\sigma\le1$ this is the earlier bound $qG/n$; for $1<\sigma<1/q$ the slower parasite is paid for by
the factor $\sigma$ in $\tilde q=q\sigma$. Let $R_\beta(G)=G(G+1)\cdots(G+\beta-1)$ be the rising
factorial and $P_a(m)=\Gamma(m+a)/\Gamma(m)$, so $R_\beta=P_\beta$ on positive integers. Since
$R_\beta(G+1)/R_\beta(G)=1+\beta/G$, \eqref{eq:pgene} gives
$\E[R_\beta(G_{\rm next})\mid x]\le R_\beta(G)(1+\alpha/n)$ with $\alpha:=\tilde q\beta$. Iterating along the cycle,
\begin{equation}\label{eq:supermart}
\E_x\Bigl[\frac{R_\beta(G_N)}{P_\alpha(N)}\Bigr]\le\frac{R_\beta(G)}{P_\alpha(n_x)}=:w(x),
\end{equation}
because $\prod_{m=n}^{N-1}(1+\alpha/m)=P_\alpha(N)/P_\alpha(n)$ telescopes exactly.

\paragraph{Step 1: exponents, test vector and two a-priori bounds.} Put
\[
\beta=\Bigl\lceil\frac{2}{1-\tilde q}\Bigr\rceil\ (\ge3),\qquad \alpha=\tilde q\beta,\qquad L=N^{2\beta+2}.
\]
Then $(1-\tilde q)\beta\ge2$ hence $2\cdot2^{\alpha-\beta}\le\frac12$. Call a newborn \emph{normal} if $n_x\le3N/4$ and \emph{oversized}
otherwise, and define
\[
v(x)=w(x)\ \text{(normal)},\qquad v(x)=L\,w(x)\ \text{(oversized)}.
\]
Two elementary bounds replace the loose constants of the qualitative argument.
\begin{itemize}
\item \emph{Upper bound, every state $y$ with $n_y\le N$.} $P_\beta$ is increasing, so
$w(y)\le P_\beta(n_y)/P_\alpha(n_y)=\Gamma(n_y+\beta)/\Gamma(n_y+\alpha)$. Log-convexity of $\Gamma$ and
$\psi(t)<\ln t$ give $\Gamma(x+s)/\Gamma(x)\le(x+s)^s$ for $x>0,s\ge0$; with $x=n_y+\alpha$,
$s=\beta-\alpha$,
\begin{equation}\label{eq:wup}
w(y)\le(N+\beta)^{\beta-\alpha}.
\end{equation}
(This avoids dividing by $P_\alpha(1)=\Gamma(1+\alpha)$, which is smaller than one for
$\alpha\in(0,1)$.)
\item \emph{Lower bound, every non-sterile newborn $x$.} $R_\beta(G)\ge R_\beta(1)=\beta!$ and
$P_\alpha(n_x)\le P_\alpha(N)\le(N+\alpha)^\alpha$, so $w(x)\ge(N+\beta)^{-\alpha}$.
\end{itemize}
By the Collatz--Wielandt upper bound (Lean \texttt{specRad\_le\_of\_test}) it suffices to show $T(r)v\le\lambda v$
for some $\lambda<1$. Write $T(r)v(x)=2\,\E_x[e^{-r\tau}v(D)]$, where $\tau$ is the cycle time and $D$
one daughter.

\paragraph{Step 2: gene-rich divisions.} Fix $\delta>0$, chosen in Step~3, and let
$A=\{G_N\ge\delta N\}$. Assume
\begin{equation}\label{eq:Ncond}
\delta N\ge21\beta^2,\qquad N\ge726\,\beta^3\ln N .
\end{equation}
Let $K_0=\alpha+\beta+3$ and $t=\sqrt{K_0N\ln N/2}$.
\begin{itemize}
\item \emph{Numerator (binomial halving).} Expanding $R_\beta$ in falling factorials with the unsigned
Lah numbers $L(\beta,\beta-m)=\binom{\beta-1}{m}\beta^{\underline m}$ and using
$\E(G')_{\underline j}=2^{-j}(G_N)_{\underline j}$ and
$(G_N)_{\underline{\beta-m}}\le R_\beta(G_N)\,y^{m}$ with $y=1/(G_N-\beta+1)$,
\[
\E[R_\beta(G')\mid G_N]\le2^{-\beta}R_\beta(G_N)\sum_{m<\beta}L(\beta,\beta-m)2^m y^m
\le2^{-\beta}R_\beta(G_N)\,e^{2\beta^2y},
\]
by the Lah bound. On $A$, \eqref{eq:Ncond} gives
$2\beta^2y\le0.1$.
\item \emph{Denominator (Gamma ratio).} From $\frac{d}{dx}\ln P_\alpha(x)\le\alpha\psi'(x)\le\alpha(1/x+1/x^2)$,
\[
\ln\frac{P_\alpha(a)}{P_\alpha(b)}\le\alpha\Bigl[\ln\frac ab+\frac1b-\frac1a\Bigr]\qquad(a\ge b>0).
\]
Take $a=N$ and $b=N/2-t$. Since $\alpha\le\beta-2$ and $K_0\le2\beta+1$, \eqref{eq:Ncond} gives
$\alpha\cdot2t/N=\sqrt{2\alpha^2K_0\ln N/N}\le\sqrt{10\beta^3\ln N/N}\le0.118$ and $2t/N\le0.03$,
hence $P_\alpha(N)/P_\alpha(N/2-t)\le2^\alpha e^{0.135}$.
\item \emph{Small daughters.} Hoeffding's inequality \cite{hoeffding63} gives $\Pr(n'<N/2-t)\le e^{-2t^2/N}=N^{-K_0}$, and by
\eqref{eq:wup} these daughters contribute at most $(N+\beta)^{\beta-\alpha}N^{-K_0}\le2N^{-3}(N+\beta)^{-\alpha}\le2N^{-3}w(x)$.
\item \emph{Oversized daughters.} $\Pr(n'>3N/4)\le e^{-N/8}$, and the extra weight $L$ costs at most
$L(N+\beta)^{\beta-\alpha}e^{-N/8}\le N^{-3}w(x)$, because \eqref{eq:Ncond} gives
$N/8\ge(3\beta+6)\ln N$.
\end{itemize}
Since $P_\alpha$ is increasing, a daughter with $n'\ge N/2-t$ has $w(D)\le R_\beta(G')/P_\alpha(N/2-t)$.
Combining the four items with \eqref{eq:supermart} and $e^{-r\tau}\le1$,
\begin{equation}\label{eq:rich}
2\,\E_x\bigl[e^{-r\tau}v(D)\mathbf 1_A\bigr]\le\bigl(2\cdot2^{\alpha-\beta}e^{0.235}+6N^{-3}\bigr)w(x)
\le\bigl(0.633+6N^{-3}\bigr)w(x).
\end{equation}

\paragraph{Step 3: gene-poor divisions. This is the only place where $r>0$ is used.} The gene count
never decreases, so on $A^c$ it stayed below $\delta N$ for the whole cycle. The cooperation factor
satisfies $\Phi\le G/(gn)$ by admissibility, and
$W+u/\sigma\le n/\sigma_-$. Every reaction therefore has total rate at most
$\Lambda=\delta N/(g\sigma_-)$. Conditional on the embedded jump chain, the holding times are
independent exponentials with rates $\lambda_k\le\Lambda$, and $A^c$ is measurable with respect to
the jump chain. A normal newborn needs at least $N/4$ reactions, so
\[
\E_x\bigl[e^{-r\tau}\mathbf 1_{A^c}\bigr]\le\Bigl(\frac{\Lambda}{\Lambda+r}\Bigr)^{N/4}
\le\exp\Bigl(-\frac N4\ln\bigl(1+\tfrac r\Lambda\bigr)\Bigr)\le\exp\Bigl(-\frac{\rho\,\sigma_-\ln2}{4\delta}\Bigr),
\]
using $r/\Lambda=\rho\sigma_-/(\delta N)\le1$ and $\ln(1+z)\ge z\ln2$ on $[0,1]$. Choose
\[
\delta=\frac{\rho\,\sigma_-\ln2}{4(\alpha+\beta+2)\ln N},
\]
so the right side equals $N^{-(\alpha+\beta+2)}$. With $\E[v(D)\mid\text{cycle}]\le(1+Le^{-N/8})(N+\beta)^{\beta-\alpha}\le2(N+\beta)^{\beta-\alpha}$,
\begin{equation}\label{eq:poor}
2\,\E_x\bigl[e^{-r\tau}v(D)\mathbf 1_{A^c}\bigr]\le4(N+\beta)^{\beta-\alpha}N^{-(\alpha+\beta+2)}\le8N^{-2}w(x).
\end{equation}
At $r=0$ the discount equals one, so this estimate cannot suppress slow paths
(Remark~\ref{rem:zero}).

\paragraph{Step 4: oversized newborns.} For oversized $x$, $v(x)=Lw(x)\ge N^{2\beta+2}(N+\beta)^{-\alpha}$,
while $T(r)v(x)\le2\sup_D\E v(D)\le4(N+\beta)^{\beta-\alpha}$. Hence
$T(r)v(x)\le8N^{-2}v(x)$.

\paragraph{Conclusion.} The first condition in \eqref{eq:Ncond} reads
$\rho\ge84(\alpha+\beta+2)\beta^2\ln N/(\sigma_-N\ln2)$; since $\alpha+\beta+2\le\frac83\beta$ for
$\beta\ge3$, it holds whenever
\[
\rho\ \ge\ \rho_1:=\frac{324\,\beta^3\ln N}{\sigma_-\,N}.
\]
The requirement $r/\Lambda\le1$ of Step~3 is equivalent to $4(\alpha+\beta+2)\ln N\le N\ln2$, which
follows from \eqref{eq:Ncond}. For $\rho\ge\rho_1$, Steps 2--4 therefore give $T(r)v\le(0.633+14N^{-2})v<v$. By
\texttt{specRad\_le\_of\_test}, $\rho(T(r))<1$ throughout that range. Hence any nonnegative root satisfies
\[
\frac{r^*}{r_0}\le\frac{324\,\beta^3\ln N}{\sigma_-N}\le\frac{4.4\cdot10^{3}\,\ln(2gM)}{\sigma_-(1-\tilde q)^3\,gM}
\qquad\text{whenever } 2gM\ge726\,\beta^3\ln(2gM),
\]
using $\beta\le3/(1-\tilde q)$. For fixed $q,\sigma$, choose $N_0$ so that for all $N\ge N_0$,
$726\beta^3\ln N/N<1$ and $324\beta^3\ln N/N<\varepsilon\sigma_-$.
This is possible since $\ln N/N\to0$, and excludes all $gr\ge\varepsilon$ uniformly. \qed

\paragraph{Remarks.}
\begin{enumerate}
\item \emph{Where each hypothesis enters.} $q\sigma<1$ enters only through \eqref{eq:pgene} (via
$\tilde q<1$), $\theta\le1$ only through $W\le G$, and $r>0$ only in Step~3. The cooperation law
enters only through $\Phi\le G/(gn)$, which holds for the geometric, harmonic and minimum laws.
\item \emph{Rate.} For fixed $g,q,\sigma$ the upper bound is of order $\ln M/M$.
The critical-tail approximation at $\sigma=1$ suggests a $1/M$ scale. A matching
lower bound has not been proved.
\end{enumerate}

%% file: appendix_other.tex
\section{The fluid limit and the protocell Eigen threshold}\label{app:fluid}
In the balanced fluid approximation we neglect fluctuations at division and assume
equal shares among genes. Write $f=G/n$ for the gene fraction. With the geometric cooperation law, $\Phi=f/g$ for a
balanced cell, and
\[
\dot G=q\,\Phi G,\qquad \dot u=(1-q)\Phi G+\Phi u/\sigma,\qquad \dot n=\Phi\,n\,h(f),\quad
h(f)=f+\frac{1-f}{\sigma}.
\]
Hence $\dot f=\Phi f\,(q-h(f))$, or in the cell's own clock
\begin{equation}\label{eq:fluid}
\frac{df}{d\ln n}=f\Bigl(\frac{q}{h(f)}-1\Bigr).
\end{equation}
\begin{itemize}
\item \emph{$0\le q<1$, $\sigma>0$, $q\sigma<1$.} Then $h(f)>q$ on $[0,1]$, so
positive $f$ decreases along every cycle, division preserves $f$ in the limit, and $f\to0$ along the lineage:
the cell is overrun. This is the fluid shadow of Theorem~\ref{thm:collapse}.
\item \emph{$q\sigma>1$ (necessarily $\sigma>1$).} $h$ is strictly increasing and $h(f^*)=q$ at
\[
f^*=\frac{q\sigma-1}{\sigma-1}\in(0,1]
\]
(Lean \texttt{fluidH\_plateau}). For $f>f^*$ the bracket in
\eqref{eq:fluid} is negative and for $f<f^*$ positive, so $f^*$ is globally attracting on $(0,1]$; Lean \texttt{fluid\_tendsto\_plateau} proves
convergence for every solution, and \texttt{fluid\_tendsto\_zero} the case $q<1$, $q\sigma<1$. At
$f^*$ the cell grows at rate $\dot n/n=\Phi q=qf^*/g$, every cell is identical, and between-cell
selection has nothing to act on. This suggests the limiting formula
\begin{equation}\label{eq:plateau}
\rho(\infty)=\lim_{M\to\infty}\frac{r^*}{r_0}=q\,\frac{q\sigma-1}{\sigma-1}.
\end{equation}
\end{itemize}
The finite computations in Table~\ref{tab:fluid} support the prediction. Lean proves the ODE
limits. Exchanging the fluid limit with the renewal root remains open. The approach to the plateau is from above and slow
(roughly $M^{-0.6}$ at $g=1$, $q=0.8$, $\sigma=1.5$), because finite-$M$ cells still benefit from
between-cell selection.

\begin{table}[!htbp]\centering\small
\caption{Exact renewal root $\rho=r^*/r_0$ against the fluid plateau \eqref{eq:plateau}.}\label{tab:fluid}
\begin{tabular}{@{}lcccccc@{}}\toprule
$(g,q,\sigma)$, $\theta=1$ & $q\sigma$ & $M=8$ & $M=32$ & $M=128$ & $M=256$ & plateau\\\midrule
$(1,0.9,2)$ & 1.8 & 0.776 & 0.738 & 0.725 & 0.7225 & 0.72\\
$(1,0.6,3)$ & 1.8 & 0.323 & 0.270 & 0.249 & 0.2449 & 0.24\\
$(1,0.8,1.5)$ & 1.2 & 0.551 & 0.441 & 0.373 & 0.353 & 0.32\\
$(1,0.8,1.2)$ & 0.96 & 0.515 & 0.343 & 0.211 & 0.160 & 0\\\midrule
 & & $M=8$ & $M=12$ & $M=16$ & $M=20$ & \\\midrule
$(2,0.9,2)$ & 1.8 & 0.730 & 0.729 & 0.727 & 0.726 & 0.72\\
$(2,0.6,3)$ & 1.8 & 0.272 & 0.267 & 0.263 & 0.260 & 0.24\\
\bottomrule\end{tabular}
\end{table}

\section{Hypercycle proofs}\label{app:hc}
\paragraph{Bulk non-permanence (Theorem~\ref{thm:bulk}).} Member $i$ is copied at rate $cx_{i-1}x_i$
(catalysed by its predecessor), producing faithful copies with probability $q$; its parasite $u_i$ is
replicated with the same catalysis at rate $cx_{i-1}u_i/\sigma$ and receives the mutant flux
$c(1-q)x_{i-1}x_i$. A common dilution flux cancels in log-ratios, so
\[
\frac{d}{dt}\ln\frac{u_i}{x_i}=c x_{i-1}\Bigl(\frac1\sigma-q\Bigr)+c(1-q)x_{i-1}\frac{x_i}{u_i}\ \ge\ c(1-q)x_{i-1}
\]
for $\sigma\le1$ (Lean \texttt{bulk\_log\_ratio\_deriv\_ge}). If every member stayed above $\delta>0$, the log
ratio would grow at least linearly and, since $u_i\le1$,
$x_i(t)\le e^{-(L_0+c(1-q)\delta t)}\to0$, a contradiction. Because the dilution flux is arbitrary,
the same argument applied from any time $T$ shows that no solution stays above $\delta$ from some
time on, so $\liminf_t\min_ix_i(t)=0$ along every positive solution (\texttt{bulk\_not\_permanent}).

\paragraph{Dimension threshold (Theorem~\ref{thm:dim}).} For the elementary hypercycle
$\dot x_i=x_i(x_{i-1}-\phi)$ on the simplex, $\phi=\sum_jx_jx_{j-1}$, the function $V=\sum_i\ln x_i$
satisfies $\dot V=\sum_ix_{i-1}-g\phi=1-g\phi$. The identities
\[
\begin{aligned}
g=2:&\quad 1-2\phi=(x_1-x_2)^2,\\
g=3:&\quad 1-3\phi=\tfrac12\bigl[(x_1-x_2)^2+(x_2-x_3)^2+(x_3-x_1)^2\bigr],\\
g=4:&\quad 1-4\phi=(x_1-x_2+x_3-x_4)^2
\end{aligned}
\]
hold on the simplex, so $\dot V\ge0$ for
$g\le4$ (Lean \texttt{hc\_drift\_nonneg}, \texttt{hc\_logprod\_mono}). Since $V$ never decreases and
$\ln x_i\ge V$ (the other logarithms are nonpositive), every member satisfies
$x_i(t)\ge\prod_jx_j(0)>0$ for $t\ge0$ (\texttt{hc\_persistent}); no member is lost. (Uniform
permanence and convergence to the interior point are classical \cite{hofbauer98}; for $g=4$ it is not exponential, because the drift
vanishes on the plane $x_1+x_3=x_2+x_4$ and the linearization is marginal.) For $g\ge5$
take $x_0=x_1=a=(1-(g-2)\varepsilon)/2$ and the other $g-2$ members equal to $\varepsilon=1/(20g)$; then
$\phi\ge a^2\ge(19/40)^2>1/g$ and $\dot V<0$ at an interior point (\texttt{hc\_drift\_neg\_ge5}). The
linearization at $x^*=1/g$ has, on directions tangent to the simplex, the eigenvectors
$(\omega^{kj})_j$ with eigenvalues $\omega^{-k}/g$, $\omega=e^{2\pi i/g}$, $k=1,\dots,g-1$, and
$\operatorname{Re}\omega^{-1}=\cos(2\pi/g)>0$ for $g\ge5$ (\texttt{hc\_jacobian\_hasDeriv},
\texttt{hc\_unstable\_ge5}): the centre is linearly unstable. It is not a repeller, since the
eigenvalues with $k$ near $g/2$ have negative real part, and the system stays permanent
\cite{hofbauer98}. Stable periodic solutions are known \cite{hofbauer91}. In our computations
the minimum share along the orbit is roughly
$10^{7.4-2g}$ (Proposition~\ref{prop:cellhpc}, Figure~\ref{fig:hc}a).

\section{Derivation of the ceiling laws}\label{app:laws}
We use a branching approximation along one daughter lineage while the gene fraction
is near one. Let $s=\ln(n/(gM))$ range from $0$ to $\ln2$. Since $dn=gM e^s\,ds$, we
approximate the mean number of new mutants by $(1-q)gM e^s\,ds$. For an immigrant
at $s$, a Yule process of relative rate $1/\sigma$ gives the pre-division generating function
\[
 H_s(z)=\frac{p_s z}{1-(1-p_s)z},\qquad p_s=e^{-(\ln2-s)/\sigma}.
\]
Independent assortment replaces $z$ by $(1+z)/2$ exactly once.
\begin{itemize}
\item \emph{$\sigma<1$ (supercritical).} A clone present as a singleton at birth has
extinction probability $\eta$, the smaller fixed point of $z=H_0((1+z)/2)$, namely
$\eta=1/(2^{1/\sigma}-1)$. For a new mutant at $s$ the establishment probability is
$1-H_s((1+\eta)/2)$. Treating establishment as loss of that lineage and converting
from a doubling cycle to relative growth gives the approximation
\[
  \ell_{\rm mut}\simeq(1-q)gM\kappa(\sigma),\qquad
  \kappa(\sigma)=\frac1{\ln2}\int_0^{\ln2}e^s[1-H_s((1+\eta)/2)]\,ds .
\]
At $\sigma=0.7$ numerical quadrature gives $0.41591$, compared with $0.41589$ from
$2\ln2\,(1-\sigma)$.
\item \emph{$\sigma=1$ (critical).} Clones neither grow nor shrink on average, so the parasite count
along the spine performs a critical branching walk with immigration. A closure using a geometric weight
$y^u$ for the parasite count suggests
$\ln2\cdot\rho=(1-\rho)^2/(2(1-q)^2gM)$. A competing closure retaining a drift-slowing term predicts
$\rho\to\frac12$ instead; the exact kernel at $M=256$ and $400$ rejects it (0.7393 and 0.7012
predicted against 0.6839 and 0.6229).
\end{itemize}
In the reported comparisons the critical law is accurate to within $1\%$ for $(1-q)\sqrt{gM}\le0.4$ and to within about $10\%$ at
$0.6$. Near $(1-q)\sqrt{gM}\approx1$ it fails: at $q=0.9$, $g=16$, $M=6$ the law (with the
$q=1$ loads) gives $\rho\approx0.28$ while the stationary simulation is extinct, because the parasite
fraction is no longer small.

\section{Checking the finite spectral bounds}\label{app:cw}
Use row kernels and restrict both index sets to viable states. On newborns the operator
is $T=2AS$. On division states we evaluate $K=2SA$ instead. The nonzero eigenvalues
coincide, since multiplication by $S$ or $A$ carries an eigenvector with nonzero
eigenvalue to a nonzero eigenvector of the other product.

For a division vector $v$, set $h=v$ at size $N$ and $h=0$ at sterile states.
At smaller viable states $x=(a,b,u)$, write $G=a+b$, $n=G+u$ and $h_j=h(x+e_j)$.
Part~A uses $\Phi=G/(2n)$ and exact fractions throughout the recursion
\[
 h(x)=\frac{\Phi\{q(ah_1+bh_2)+[(1-q)G+u/\sigma]h_3\}}
                 {\Phi(G+u/\sigma)+r}.
\]
For an upper bound we require positive entries on all viable division states.
For a lower bound a nonzero, nonnegative vector suffices, taking ratios only on its
positive support. Nonnegative entries ensure the required inequality off the support.

For Part~B, $\Phi=\sqrt{ab}/n$ and $r=3/10$. Clearing denominators gives
\[
 h(x)=\frac{d[343(ah_1+bh_2)+(7G+500u)h_3]}{d(350G+500u)+105n},
 \qquad d=\sqrt{ab}.
\]
This expression is nondecreasing in $d$ and each $h_j$. We use floating-point
power iteration only to propose a positive vector, scaled to maximum one and rounded to
integer multiples of $1/B$, with $B=10^{65}$ and minimum entry $1/B$.
For a lower bound replace $d$ by $\lfloor\sqrt{abB^2}\rfloor/B$ using integer square
root, and round each backward value down to the same grid. For an upper bound add
$1/B$ to that approximation of $d$ and round each value up. Induction on $N-n$
encloses $Av$ in the chosen direction. Finally, for a division state $y$, compute
\[
 (Kv)(y)=2^{1-N}\sum_{x\le y}\left(\prod_{j=1}^3\binom{y_j}{x_j}\right) h(x)
\]
with exact binomial coefficients, applying the same bound to the sum. The extremal
ratios are evaluated as fractions and rounded outwards for display. This verification
uses no estimate of the error in the proposed eigenvector.

%% file: appendix_lean.tex
\section{Lean declaration map}\label{app:lean}
The formal statements are collected in a Lean~4 package (toolchain \texttt{v4.35.0}) on Mathlib
\cite{lean4,mathlib2020}. \texttt{Challenge.lean} states each result below with its definitions and
imports only Mathlib. Its 27 statement placeholders are deliberate. The proofs in
\texttt{Solution.lean} and the library compile with warnings treated as errors and no
\texttt{sorry}. They use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The model enters the package literally. A composition is a vector of gene and parasite counts; the
Laplace-discounted cycle kernel is defined by the reaction-by-reaction recursion
$A_{k+1}(x,y)=\sum_s\frac{\lambda_s(x)}{\Lambda(x)+r}A_k(x+e_s,y)$, binomial division by
$\prod_s\binom{y_s}{z_s}2^{-y_s}$, and the renewal operator $T(r)=2A(r)S$ by a finite matrix over
viable newborns, whose spectral radius is the largest modulus of a complex eigenvalue.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{9.5cm}@{}}
\toprule
Declaration & Statement\\
\midrule\endhead
\bottomrule\endfoot
\texttt{viable\_prob\_le} & $\prod_i(1-2^{-m_i})\le(1-2^{-2M})^g$ when $\sum_im_i\le2gM$ (Thm.~\ref{thm:floor})\\
\texttt{renewal\_rowsum\_le} & every row sum of $T(r)$ is at most $2(1-2^{-2M})^g$, for every chemistry and every $r\ge0$\\
\texttt{floor\_specRad\_lt\_one} & $4^M\le g\Rightarrow\rho(T(r))<1$ for every chemistry and every $r\ge0$\\
\texttt{specRad\_le\_of\_test} & Collatz--Wielandt upper bound for $T\ge0$, $\lambda\ge0$: $T v\le\lambda v$, $v>0$ $\Rightarrow\rho(T)\le\lambda$\\
\texttt{sum\_geneWeight\_le} & $W=\sum_in_i^{1-\theta}\bar n^\theta\le G$ for $\theta\in[0,1]$ (matched kinetics)\\
\texttt{geometricCoop\_admissible}, \texttt{harmonicCoop\_admissible}, \texttt{minimumCoop\_admissible} & the three cooperation laws satisfy $\Phi\ge0$ and $\Phi n\le G/g$\\
\texttt{collapse\_specRad\_lt\_one} & Thm.~\ref{thm:collapse}: for $0<q<1$, $\sigma>0$, $q\sigma<1$, $\theta\in[0,1]$, any admissible cooperation law and $2gM\ge726\beta^3\ln(2gM)$, $g r\ge324\beta^3\ln(2gM)/(\sigma_-2gM)\Rightarrow\rho(T(r))<1$\\
\texttt{collapse\_rate\_le} & the second inequality of Thm.~\ref{thm:collapse}\\
\texttt{collapse\_uniform} & for fixed $0<q<1$, $\sigma>0$, $q\sigma<1$ and $\varepsilon>0$, one size cutoff excludes all $gr\ge\varepsilon$ for all positive $g,M$, $\theta\in[0,1]$ and admissible laws\\
\texttt{fluidH\_plateau} & $h(f^*)=q$ (Prop.~\ref{prop:fluid})\\
\texttt{fluid\_tendsto\_plateau} & $0<q\le1$, $q\sigma>1$: every fluid trajectory started in $(0,1]$ converges to $f^*$\\
\texttt{fluid\_tendsto\_zero} & $0\le q<1$, $\sigma>0$, $q\sigma<1$: every fluid trajectory started in $[0,1]$ converges to $0$\\
\texttt{linkage\_root} & $R>0$, $r\ge0$: $(1+q^g)R/(R+r)=1\iff r=q^gR$ (Prop.~\ref{prop:link}); the renewal equation is the modelling input\\
\texttt{laplace\_exp\_holding} & $R>0$, $r\ge0$: $\int_0^\infty Re^{-Rt}e^{-rt}\,dt=R/(R+r)$\\
\texttt{slow\_parasites\_iff}, \texttt{slow\_parasites\_g2}, \texttt{sigmaStar\_tendsto} & Cor.~\ref{cor:slow}\\
\texttt{bulk\_log\_ratio\_deriv\_ge}, \texttt{bulk\_not\_permanent} & Thm.~\ref{thm:bulk}: $\frac{d}{dt}\ln(u_i/x_i)\ge c(1-q)x_{i-1}$; for $c>0$, $0<\sigma\le1$, $q<1$, $u_i\le1$ and any common dilution, no positive solution keeps every member above $\delta>0$ from some time on\\
\texttt{hc\_drift\_nonneg}, \texttt{hc\_logprod\_mono}, \texttt{hc\_persistent} & Thm.~\ref{thm:dim}(1): $1-g\phi\ge0$ on the simplex, $V$ nondecreasing along positive simplex solutions on the real line, and $x_i(t)\ge\prod_jx_j(0)$ for $t\ge0$, $g\le4$\\
\texttt{hc\_drift\_neg\_ge5}, \texttt{hc\_jacobian\_hasDeriv}, \texttt{hc\_unstable\_ge5} & Thm.~\ref{thm:dim}(2): $\dot V<0$ at an interior point; the Jacobian at the centre has an eigenvector tangent to the simplex with eigenvalue $e^{-2\pi i/g}/g$, of positive real part, $g\ge5$\\
\end{longtable}}

Outside Lean are root existence, the identification of the lineage growth rate with the renewal root and the
extinction of a lineage with $\rho(T(0))<1$, the limit $M\to\infty$ in
Proposition~\ref{prop:fluid}, the ceiling laws, the certificates of Theorem~\ref{thm:cw}, uniform
permanence of the hypercycle (classical), and the numerical propositions.